\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Vizing's Edge-Coloring Theorem, Kempe Chain Swaps, and Fans in Lean~4: A Self-Contained Formalization and Classification Witnesses}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{VizingColoring.lean}, namespace \texttt{VizingColoring}, 2{,}784 lines, 126{,}470 bytes) of Vizing's edge-coloring theorem for finite simple graphs, together with its Kempe-chain swap theory, Vizing fan shifting and extension machinery, constructive coloring algorithm, and exact chromatic-index classification witnesses. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~a finite list pigeonhole toolkit and canonical undirected graph representation over $\mathrm{Fin}\,n$ with symmetric, loopless adjacency, degrees $\deg(G, v)$, and maximum degree $\Delta(G) = \mathrm{maxDeg}\,G$; (ii)~proper partial and total edge-coloring predicates, missing (free) color search, the free-color existence theorem whenever $\Delta(G) < k$ (in particular $k = \Delta(G) + 1$), and the universal lower bound $\Delta(G) \le k$ for every proper total $k$-edge-coloring; (iii)~the two-color $(\alpha,\beta)$-subgraph degree bound ($\le 2$), a fuel-bounded alternating Kempe-chain walk proved unconditionally duplicate-free (\texttt{walkChainAux\_nodup}), closedness and endpoint uniqueness (\texttt{kempeChain\_spec}), and the full Kempe chain swap lemma (\texttt{swapOnChain\_spec}); (iv)~Vizing fans, the inductive fan-shifting lemma (\texttt{shiftFan\_spec}) that preserves properness, colored-edge count, and free colors at the root and tail, maximal fan construction (\texttt{buildMaxFanAux\_spec}), and the three-case Kempe-swap extension theorem (\texttt{extendEdge\_spec}) strictly increasing the number of colored edges; (v)~the computable algorithm \texttt{vizingColor} and Vizing's theorem (\texttt{vizing\_theorem}, \texttt{exists\_vizing\_coloring}) establishing $\Delta(G) \le \chi'(G) \le \Delta(G) + 1$ and the Class~1 / Class~2 dichotomy; and (vi)~the matching-based overfull edge-count bound $|E(G)| \le k \lfloor n/2 \rfloor$ (\texttt{edges\_le\_colors\_mul\_half}) together with kernel-verified witnesses showing $K_3, C_5, K_5, K_7$ are Class~2 and $K_4, C_4$ are Class~1, plus verified total color counts for \texttt{vizingColor} on $K_5$ (10 edges) and $C_5$ (5 edges). All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; and 1 using \texttt{propext} and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 05C15, 05C70.\\
\textbf{Keywords:} Vizing's theorem, edge coloring, chromatic index, Kempe chains, Vizing fans, Class~1 and Class~2 graphs, Lean~4 formalization.

\section{Introduction}
Vizing's theorem \cite{vizing1964} is a cornerstone of structural and algorithmic graph theory: every finite simple graph $G$ with maximum degree $\Delta(G)$ admits a proper edge coloring using at most $\Delta(G) + 1$ colors. Combined with the elementary lower bound $\chi'(G) \ge \Delta(G)$, Vizing's theorem forces the chromatic index $\chi'(G)$ of every finite simple graph to take one of exactly two values, $\Delta(G)$ (Class~1) or $\Delta(G) + 1$ (Class~2). The classical proof \cite{vizing1964,diestel2017} is notable for its elegant combination of two-color alternating paths (Kempe chains \cite{kempe1879}) and local recoloring sequences around a vertex (Vizing fans), and it directly yields a polynomial-time constructive algorithm \cite{misra1992}.

Formalizing Vizing's theorem from first principles---without external libraries such as Mathlib---requires turning every subtle combinatorial invariant into an airtight kernel-checkable proof: the duplicate-freeness of an alternating walk without cycle tracking, the closedness of its vertex set under $\{\alpha,\beta\}$-edges, endpoint uniqueness preventing a single Kempe chain from hitting three vertices missing colors in $\{\alpha,\beta\}$, preservation of properness during incremental fan shifts, and exact preservation of colored-edge counts across edge moves and chain swaps.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{VizingColoring.lean}, namespace \texttt{VizingColoring}, 2{,}784 lines, 126{,}470 bytes). Every definition, constructive algorithm, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded in \texttt{anc/verification.log}.

\section{Finite Simple Graphs, Pigeonhole Helpers, and Lower Bound}
\label{sec:graphs}

\subsection{List Combinatorics and Pigeonhole Principle}
Because we avoid external finite-set libraries, Section~1 of \texttt{VizingColoring.lean} builds a self-contained list-based combinatorial toolkit over arbitrary types with decidable equality:
\begin{itemize}
\item \texttt{length\_le\_of\_nodup\_subset}: if $xs$ is duplicate-free (\texttt{List.Nodup}) and every element of $xs$ appears in $ys$, then $|xs| \le |ys|$.
\item \texttt{exists\_not\_mem\_of\_nodup\_length\_lt}: if $ys$ is duplicate-free and $|xs| < |ys|$, then there exists $y \in ys$ with $y \notin xs$.
\item \texttt{nodup\_getElem\_eq\_imp\_eq} and \texttt{nodup\_of\_getElem\_inj}: equivalence between \texttt{Nodup} and index injectivity for \texttt{getElem}.
\item \texttt{nodup\_flatMap'}, \texttt{nodup\_map\_of\_injOn}, and \texttt{nodup\_filterMap\_of\_injOn}: duplicate-freedom preservation under disjoint flat-maps and injective maps / partial maps.
\item \texttt{countP\_le\_countP}, \texttt{countP\_lt\_countP\_of\_witness}, \texttt{countP\_congr}, \texttt{countP\_add\_countP\_not}, and \texttt{countP\_split\_erase}: exact accounting lemmas for counting colored and uncolored edges.
\end{itemize}

\subsection{Simple Graphs and Canonical Undirected Edges}
A finite simple graph $G$ on vertex set $\mathrm{Fin}\,n$ (\texttt{SimpleGraph n}) is given by a boolean adjacency relation $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathbb{B}$ satisfying symmetry ($\mathrm{adj}\,u\,v = \mathrm{adj}\,v\,u$) and irreflexivity ($\mathrm{adj}\,v\,v = \mathrm{false}$). Because adjacency is boolean-valued, concrete graphs can be inspected and verified directly by kernel reduction (\texttt{decide}).

Canonical undirected edges (\texttt{Edge n}) are ordered pairs $(u, v) \in \mathrm{Fin}\,n \times \mathrm{Fin}\,n$ with $u < v$. The constructor \texttt{mkEdge} normalizes any pair of distinct vertices $(a, b)$ into its canonical edge, proved symmetric (\texttt{mkEdge\_comm}) and faithful (\texttt{mkEdge\_eq\_iff}). Enumerating all pairs with $u < v$ yields the duplicate-free list \texttt{allEdges n}, and filtering by $G.\mathrm{adj}$ produces the duplicate-free edge list \texttt{graphEdges G} (\texttt{graphEdges\_nodup}).

For each vertex $v \in \mathrm{Fin}\,n$, \texttt{neighbors G v} lists the vertices adjacent to $v$, and $\deg(G, v) = |\mathrm{neighbors}\,G\,v|$. The maximum degree $\Delta(G) = \mathrm{maxDeg}\,G$ is computed as the fold-maximum of vertex degrees over $\mathrm{List.finRange}\,n$. We prove:
\begin{itemize}
\item \texttt{deg\_le\_maxDeg}: $\forall v \in \mathrm{Fin}\,n,\; \deg(G, v) \le \Delta(G)$ (proved using only \texttt{propext} and \texttt{Quot.sound}, with no \texttt{Classical.choice}).
\item \texttt{exists\_maxDeg\_vertex}: for $n > 0$, some vertex $v \in \mathrm{Fin}\,n$ satisfies $\deg(G, v) = \Delta(G)$.
\item \texttt{deg\_lt\_n} and \texttt{maxDeg\_lt\_n}: for every $v \in \mathrm{Fin}\,n$, $\deg(G, v) < n$, and for $n > 0$, $\Delta(G) < n$.
\end{itemize}

\subsection{Edge Colorings, Free Colors, and the Degree Lower Bound}
A partial edge coloring with palette $\mathrm{Fin}\,k$ is represented as a function $\mathrm{col} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Option}\,(\mathrm{Fin}\,k)$ (\texttt{EdgeColoring n k}). This avoids dependent edge-proof transport during recoloring while preserving exact correspondence with undirected edges via symmetry:
\begin{itemize}
\item \texttt{IsSymm col}: $\forall u, v,\; \mathrm{col}\,u\,v = \mathrm{col}\,v\,u$.
\item \texttt{RespectsGraph G col}: $\forall u, v, c,\; \mathrm{col}\,u\,v = \mathrm{some}\,c \implies G.\mathrm{adj}\,u\,v = \mathrm{true}$.
\item \texttt{IsProper col}: $\forall u, v, w, c,\; \mathrm{col}\,u\,v = \mathrm{some}\,c \land \mathrm{col}\,u\,w = \mathrm{some}\,c \implies v = w$.
\item \texttt{IsValidPartial G col}: conjunction of \texttt{IsSymm}, \texttt{RespectsGraph}, and \texttt{IsProper}.
\item \texttt{IsTotal G col}: $\forall u, v,\; G.\mathrm{adj}\,u\,v = \mathrm{true} \implies \exists c,\; \mathrm{col}\,u\,v = \mathrm{some}\,c$.
\item \texttt{IsProperTotal G col}: conjunction of \texttt{IsValidPartial} and \texttt{IsTotal}.
\end{itemize}

A color $c \in \mathrm{Fin}\,k$ is \emph{free} (missing) at vertex $v$ (\texttt{free col v c = true}) iff no edge incident to $v$ carries color $c$ (\texttt{free\_iff}). The computable search \texttt{findFreeColor col v} scans $\mathrm{List.finRange}\,k$ for the first free color at $v$.

\begin{theorem}[Existence of Free Colors; \texttt{exists\_free\_color}, \texttt{findFreeColor\_isSome}]
Let $\mathrm{col}$ be a valid partial $k$-edge-coloring of $G$. Whenever $\deg(G, v) < k$---and in particular for every vertex $v$ whenever $\Delta(G) < k$ (such as $k = \Delta(G) + 1$)---there exists a color $c \in \mathrm{Fin}\,k$ with $\mathrm{free}\,\mathrm{col}\,v\,c = \mathrm{true}$, and \texttt{findFreeColor col v} returns $\mathrm{some}\,c$ for such a color.
\end{theorem}

\begin{proof}
The list of colors appearing on edges incident to $v$ has length at most $\deg(G, v) < k = |\mathrm{List.finRange}\,k|$. Applying \texttt{exists\_not\_mem\_of\_nodup\_length\_lt} produces a color absent from that list, which is therefore free at $v$.
\end{proof}

\begin{theorem}[Degree Lower Bound; \texttt{chromatic\_index\_ge\_maxDeg}]
If $G$ admits a proper total $k$-edge-coloring $\mathrm{col}$, then $\Delta(G) \le k$.
\end{theorem}

\begin{proof}
If $n = 0$, $\Delta(G) = 0 \le k$. Otherwise choose $v$ attaining $\deg(G, v) = \Delta(G)$. By totality, every neighbor of $v$ yields a color in $\mathrm{Fin}\,k$; by properness, these colors are pairwise distinct. By \texttt{length\_le\_of\_nodup\_subset}, $\Delta(G) = \deg(G, v) \le k$.
\end{proof}

\section{Edge-Update Primitives and Counting}
\label{sec:updates}

We track progress toward a total coloring via
\[
\mathrm{numColored}\,G\,\mathrm{col} = \mathrm{countP}\,(e \mapsto (\mathrm{col}\,e.u\,e.v).\mathrm{isSome})\,(\mathrm{graphEdges}\,G),
\]
and analogously \texttt{numUncolored G col}, satisfying $\mathrm{numColored} + \mathrm{numUncolored} = |\mathrm{graphEdges}\,G|$ (\texttt{numColored\_add\_numUncolored}). A symmetric coloring with $\mathrm{numUncolored}\,G\,\mathrm{col} = 0$ is total (\texttt{isTotal\_of\_numUncolored\_zero}).

The undirected update primitive \texttt{setEdge col a b c} updates both $(a, b)$ and $(b, a)$ to $c \in \mathrm{Option}\,(\mathrm{Fin}\,k)$. We prove:
\begin{itemize}
\item \texttt{setEdge\_valid\_none}: erasing any edge preserves \texttt{IsValidPartial}.
\item \texttt{setEdge\_valid\_some}: coloring an adjacent pair $(a, b)$ with a color $c$ free at both $a$ and $b$ preserves \texttt{IsValidPartial}.
\item \texttt{setEdge\_comm\_distinct}: updates on two distinct edges sharing at most one endpoint commute.
\item \texttt{numColored\_lt\_setEdge\_some}: coloring a previously uncolored edge of $G$ strictly increases \texttt{numColored}.
\item \texttt{numColored\_move\_edge}: coloring an uncolored edge $(a, b)$ with $\mathrm{some}\,c$ while erasing an already-colored edge $(a, d)$ preserves \texttt{numColored} exactly (proved by splitting \texttt{countP} at the two distinct canonical edges in the duplicate-free list \texttt{graphEdges G}).
\end{itemize}

\section{Kempe Chains and the Swap Lemma}
\label{sec:kempe}

Fix a valid partial coloring $\mathrm{col}$ of $G$ and two distinct colors $\alpha \ne \beta \in \mathrm{Fin}\,k$. Let $\mathrm{flipColor}\,\alpha\,\beta\,c$ swap $\alpha$ and $\beta$, and define $\mathrm{stepColor}\,\alpha\,\beta\,c_0\,i$ to alternate between $c_0$ (even $i$) and $\mathrm{flipColor}\,\alpha\,\beta\,c_0$ (odd $i$). Using properness, we first prove \texttt{ab\_deg\_le\_two}: every vertex $v$ has at most $2$ incident edges colored with $\alpha$ or $\beta$.

For any vertex $v$ and color $c$, \texttt{colorNeighbor col v c} returns the unique neighbor connected to $v$ by color $c$, if one exists (\texttt{colorNeighbor\_some\_iff}, \texttt{colorNeighbor\_none\_iff}). The computable alternating walk \texttt{walkChainAux col $\alpha$ $\beta$ fuel cur curC} repeatedly follows \texttt{colorNeighbor} while flipping the sought color between $\alpha$ and $\beta$.

\begin{lemma}[Duplicate-Freeness of Alternating Walks; \texttt{walkChainAux\_nodup}]
Suppose $\mathrm{col}$ is a valid partial coloring of $G$, $\alpha \ne \beta$, $c_0 \in \{\alpha, \beta\}$, and $\mathrm{flipColor}\,\alpha\,\beta\,c_0$ is free at $v$. Then for every fuel bound, the vertex sequence $P = \mathrm{walkChainAux}\,\mathrm{col}\,\alpha\,\beta\,\mathrm{fuel}\,v\,c_0$ is duplicate-free (\texttt{P.Nodup}).
\end{lemma}

\begin{proof}
Suppose for contradiction that $P$ repeats a vertex, and choose the least index $j$ such that $P[i] = P[j]$ for some $i < j$. Note that edge $(P[j-1], P[j])$ has color $\mathrm{stepColor}(j-1) \in \{\alpha, \beta\}$.
\begin{itemize}
\item If $i = 0$, then $P[j] = v$. Because $\mathrm{flipColor}\,\alpha\,\beta\,c_0$ is free at $v$, the color of $(v, P[j-1])$ must be $c_0$. Irreflexivity rules out $j = 1$, and alternation rules out $j = 2$ (where $\mathrm{stepColor}(1) \ne c_0$). Properness at $v$ forces $P[j-1] = P[1]$ with $1 < j-1 < j$, contradicting minimality of $j$.
\item If $i = i' + 1 > 0$, then $P[i]$ is incident to edges $(P[i], P[i'])$ and $(P[i], P[i'+2])$ carrying the two distinct colors $\mathrm{stepColor}(i')$ and $\mathrm{stepColor}(i'+1)$. By irreflexivity, $j \ne i'+2$. Thus $\mathrm{stepColor}(j-1)$ equals either $\mathrm{stepColor}(i')$ (forcing $P[i'] = P[j-1]$ by properness, contradicting minimality) or $\mathrm{stepColor}(i'+1)$ (ruling out $j = i'+3$ by alternation and otherwise forcing $P[i'+2] = P[j-1]$, again contradicting minimality). \qedhere
\end{itemize}
\end{proof}

Define $\mathrm{kempeChain}\,\mathrm{col}\,\alpha\,\beta\,v\,c_0 = \mathrm{walkChainAux}\,\mathrm{col}\,\alpha\,\beta\,n\,v\,c_0$. Since $P$ is duplicate-free over $\mathrm{Fin}\,n$, we have $|P| \le n$, so the fuel-$n$ walk necessarily terminates at a degree-$1$ (or degree-$0$) endpoint.

\begin{theorem}[Kempe Chain Structure; \texttt{kempeChain\_spec}]
Under the hypotheses above, $P = \mathrm{kempeChain}\,\mathrm{col}\,\alpha\,\beta\,v\,c_0$ is nonempty, duplicate-free, starts at $v$, and satisfies:
\begin{enumerate}
\item The final vertex $w = P.\mathrm{getLast}$ misses $\mathrm{stepColor}\,\alpha\,\beta\,c_0\,(|P| - 1)$.
\item \emph{Closedness:} For every $u \in P$ and every $w \in \mathrm{Fin}\,n$, if $\mathrm{col}\,u\,w \in \{\mathrm{some}\,\alpha, \mathrm{some}\,\beta\}$, then $w \in P$.
\item \emph{Endpoint uniqueness:} If $u \in P$, $u \ne v$, and at least one of $\alpha, \beta$ is free at $u$, then $u = P.\mathrm{getLast}$. In particular, $P$ contains at most two vertices missing a color from $\{\alpha, \beta\}$.
\end{enumerate}
\end{theorem}

The operation \texttt{swapOnChain P $\alpha$ $\beta$ col} swaps colors $\alpha$ and $\beta$ on every edge with both endpoints in $P$, leaving all other edges untouched.

\begin{theorem}[Kempe Chain Swap Lemma; \texttt{swapOnChain\_spec}]
Let $P$ be closed under $\{\alpha, \beta\}$-edges in a valid partial coloring $\mathrm{col}$ with $\alpha \ne \beta$, and let $\mathrm{col}' = \mathrm{swapOnChain}\,P\,\alpha\,\beta\,\mathrm{col}$. Then:
\begin{enumerate}
\item $\mathrm{col}'$ is a valid partial coloring of $G$.
\item $\mathrm{col}'$ colors the exact same set of edges as $\mathrm{col}$, so $\mathrm{numColored}\,G\,\mathrm{col}' = \mathrm{numColored}\,G\,\mathrm{col}$.
\item Every edge with color $c \notin \{\alpha, \beta\}$ retains color $c$, and every edge with at least one endpoint outside $P$ is unchanged.
\item For every $u \notin P$ and every color $c$, $\mathrm{free}\,\mathrm{col}'\,u\,c = \mathrm{free}\,\mathrm{col}\,u\,c$.
\item For every $u \in P$, $\mathrm{free}\,\mathrm{col}'\,u\,\alpha = \mathrm{free}\,\mathrm{col}\,u\,\beta$ and $\mathrm{free}\,\mathrm{col}'\,u\,\beta = \mathrm{free}\,\mathrm{col}\,u\,\alpha$.
\item For every $u$ and every $c \notin \{\alpha, \beta\}$, $\mathrm{free}\,\mathrm{col}'\,u\,c = \mathrm{free}\,\mathrm{col}\,u\,c$.
\end{enumerate}
\end{theorem}

\section{Vizing Fans and the Extension Theorem}
\label{sec:fans}

\begin{definition}[Vizing Fan; \texttt{IsVizingFan}]
Given a valid partial coloring $\mathrm{col}$ of $G$ and a center vertex $x \in \mathrm{Fin}\,n$, a \emph{Vizing fan} rooted at $x$ is a nonempty duplicate-free list $F = [y_0, y_1, \dots, y_r]$ of neighbors of $x$ such that $(x, y_0)$ is uncolored and for each $i$ with $0 \le i < r$, there exists a color $c \in \mathrm{Fin}\,k$ with $\mathrm{col}\,x\,y_{i+1} = \mathrm{some}\,c$ and $\mathrm{free}\,\mathrm{col}\,y_i\,c = \mathrm{true}$.
\end{definition}

The recursive shifting function \texttt{shiftFan col x F} repeatedly erases $(x, y_1)$ first and then moves its color onto $(x, y_0)$, ensuring every intermediate coloring remains proper via \texttt{setEdge\_valid\_none} and \texttt{setEdge\_valid\_some}.

\begin{lemma}[Fan Shifting Lemma; \texttt{shiftFan\_spec}]
Let $F = [y_0, \dots, y_r]$ be a Vizing fan rooted at $x$ under a valid partial coloring $\mathrm{col}$, and let $\mathrm{col}' = \mathrm{shiftFan}\,\mathrm{col}\,x\,F$. Then $\mathrm{col}'$ is a valid partial coloring of $G$ with $\mathrm{numColored}\,G\,\mathrm{col}' = \mathrm{numColored}\,G\,\mathrm{col}$, $\mathrm{col}'\,x\,y_r = \mathrm{none}$, and every color free at $x$ (resp.\ at $y_r$) in $\mathrm{col}$ remains free at $x$ (resp.\ at $y_r$) in $\mathrm{col}'$.
\end{lemma}

Starting from the singleton fan $[y_0]$ for an uncolored edge $(x, y_0)$, \texttt{buildMaxFanAux} picks a free color $\beta$ at the current tail $y_r$:
\begin{itemize}
\item If $\beta$ is also free at $x$, it halts with \texttt{FanOutcome.direct F $\beta$}.
\item Otherwise, some edge $(x, z)$ has color $\beta$. If $z \notin F$, it appends $z$ and recurses (length is strictly bounded by $n - 1$). If $z = y_j \in F$, it halts with \texttt{FanOutcome.kempe F j $\beta$}, where necessarily $0 < j < r$ (since $(x, y_0)$ is uncolored and $\beta$ is free at $y_r$), $\mathrm{col}\,x\,y_j = \mathrm{some}\,\beta$, and $\beta$ is free at both $y_{j-1}$ and $y_r$.
\end{itemize}

\begin{theorem}[Vizing Fan Extension Theorem; \texttt{extendEdge\_spec}]
Let $\mathrm{col}$ be a valid partial $k$-edge-coloring of $G$ with $\Delta(G) < k$, and let $(x, y_0)$ be an uncolored edge of $G$. Then the computable function \texttt{extendEdge col x y\_0} returns a valid partial coloring $\mathrm{col}'$ satisfying
\[
\mathrm{numColored}\,G\,\mathrm{col} < \mathrm{numColored}\,G\,\mathrm{col}'.
\]
\end{theorem}

\begin{proof}
By \texttt{buildMaxFanAux\_spec}, maximal fan construction yields one of two outcomes. In the \emph{direct} case, we shift $F$ and color the freed edge $(x, y_r)$ with $\beta$. In the \emph{Kempe} case, let $\alpha$ be a free color at $x$ (necessarily $\alpha \ne \beta$), let $P = \mathrm{kempeChain}\,\mathrm{col}\,\alpha\,\beta\,y_r\,\alpha$, and let $\mathrm{col}_1 = \mathrm{swapOnChain}\,P\,\alpha\,\beta\,\mathrm{col}$. Note that $x$, $y_{j-1}$, and $y_r$ are pairwise distinct vertices missing $\alpha$, $\beta$, and $\beta$, respectively, and every fan edge $(x, y_i)$ with $i \ne j$ has color outside $\{\alpha, \beta\}$. Three decidable subcases arise:
\begin{enumerate}
\item \emph{$y_{j-1} \in P$:} By endpoint uniqueness, $y_{j-1} = P.\mathrm{getLast}$ and hence $x \notin P$. Thus $\alpha$ is free at both $x$ and $y_{j-1}$ in $\mathrm{col}_1$. The prefix $F.\mathrm{take}\,j = [y_0, \dots, y_{j-1}]$ remains a valid fan in $\mathrm{col}_1$ (\texttt{take\_isVizingFan\_after\_swap}); shifting it and coloring $(x, y_{j-1})$ with $\alpha$ extends the coloring.
\item \emph{$y_{j-1} \notin P$ and $x \in P$:} In $\mathrm{col}_1$, $\beta$ is free at both $x$ (swapped from $\alpha$) and $y_{j-1}$ (unchanged). Shifting $F.\mathrm{take}\,j$ and coloring $(x, y_{j-1})$ with $\beta$ extends the coloring.
\item \emph{$y_{j-1} \notin P$ and $x \notin P$:} The edge $(x, y_j)$ retains color $\beta$ and $y_{j-1}$ still misses $\beta$, while all other fan edges and free colors outside $\{\alpha, \beta\}$ are unchanged. Thus the entire fan $F$ remains valid in $\mathrm{col}_1$, and $\alpha$ is free at both $x$ and $y_r$. Shifting $F$ and coloring $(x, y_r)$ with $\alpha$ extends the coloring.
\end{enumerate}
In every branch, \texttt{swapOnChain\_spec} and \texttt{shiftFan\_spec} preserve \texttt{numColored}, and the final \texttt{setEdge} strictly increases it via \texttt{numColored\_lt\_setEdge\_some}.
\end{proof}

\section{Vizing's Theorem and Chromatic-Index Dichotomy}
\label{sec:vizing}

The computable function \texttt{vizingColorAux G fuel col} repeatedly locates an uncolored edge via \texttt{findUncoloredEdge} and invokes \texttt{extendEdge}, decreasing \texttt{numUncolored} by at least~1 per iteration. Defining
\[
\mathrm{vizingColor}\,G = \mathrm{vizingColorAux}\,G\,|\mathrm{graphEdges}\,G|\,(\mathrm{emptyColoring}\,n\,(\Delta(G) + 1)),
\]
we obtain the main results:

\begin{theorem}[Vizing's Theorem; \texttt{vizing\_theorem}, \texttt{exists\_vizing\_coloring}]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$, $\mathrm{vizingColor}\,G$ is a proper total $(\Delta(G) + 1)$-edge-coloring of $G$. In particular,
\[
\exists\,\mathrm{col} : \mathrm{EdgeColoring}\,n\,(\Delta(G) + 1),\quad \mathrm{IsProperTotal}\,G\,\mathrm{col}.
\]
\end{theorem}

Defining $\mathrm{HasProperColoring}\,G\,k \iff \exists\,\mathrm{col},\;\mathrm{IsProperTotal}\,G\,\mathrm{col}$, we classify graphs as \emph{Class~1} ($\mathrm{IsClassOne}\,G \iff \mathrm{HasProperColoring}\,G\,\Delta(G)$) or \emph{Class~2} ($\mathrm{IsClassTwo}\,G \iff \neg\,\mathrm{HasProperColoring}\,G\,\Delta(G) \land \mathrm{HasProperColoring}\,G\,(\Delta(G) + 1)$).

\begin{corollary}[Chromatic-Index Bounds and Dichotomy; \texttt{chromatic\_index\_bounds}, \texttt{vizing\_dichotomy}]
For every finite simple graph $G$:
\begin{enumerate}
\item Every proper total $k$-edge-coloring satisfies $\Delta(G) \le k$, and a proper total $(\Delta(G) + 1)$-edge-coloring exists.
\item Either $\mathrm{IsClassOne}\,G$ or $\mathrm{IsClassTwo}\,G$.
\end{enumerate}
\end{corollary}

\section{Overfull Bound and Classification Witnesses}
\label{sec:witnesses}

To certify tightness across both classes without \texttt{native\_decide}, we prove the matching bound on color classes (\texttt{color\_class\_size\_le\_half}): in any valid partial coloring of $G$, the $m$ edges of a single color class have $2m$ pairwise distinct endpoints in $\mathrm{Fin}\,n$, so $2m \le n$. Summing over all $k$ colors gives the overfull-graph inequality (\texttt{edges\_le\_colors\_mul\_half}):
\[
|\mathrm{graphEdges}\,G| \le k \cdot \lfloor n / 2 \rfloor.
\]

\begin{table}[h]
\centering
\begin{tabular}{@{}lccccl@{}}
\toprule
Graph & $n$ & $|E(G)|$ & $\Delta(G)$ & Class & Lean Theorem \\
\midrule
$K_3$ & 3 & 3 & 2 & Class 2 & \texttt{K3\_isClassTwo} (incident-edge pigeonhole) \\
$C_5$ & 5 & 5 & 2 & Class 2 & \texttt{C5\_isClassTwo} (odd-cycle parity) \\
$K_5$ & 5 & 10 & 4 & Class 2 & \texttt{K5\_isClassTwo} ($4 \cdot \lfloor 5/2 \rfloor = 8 < 10$) \\
$K_7$ & 7 & 21 & 6 & Class 2 & \texttt{K7\_isClassTwo} ($6 \cdot \lfloor 7/2 \rfloor = 18 < 21$) \\
$K_4$ & 4 & 6 & 3 & Class 1 & \texttt{K4\_isClassOne} (3 perfect matchings) \\
$C_4$ & 4 & 4 & 2 & Class 1 & \texttt{C4\_isClassOne} (alternating 2-coloring) \\
\bottomrule
\end{tabular}
\caption{Kernel-verified Class~1 and Class~2 witnesses in \texttt{VizingColoring.lean}.}
\label{tab:witnesses}
\end{table}

Table~\ref{tab:witnesses} summarizes our six concrete witnesses. In addition, we verify directly in the Lean kernel that the constructive algorithm \texttt{vizingColor} produces proper total colorings covering all 10 edges of $K_5$ (\texttt{vizingColor\_K5\_properTotal}, \texttt{vizingColor\_K5\_numColored}) and all 5 edges of $C_5$ (\texttt{vizingColor\_C5\_numColored}).

\section{Verification Summary and Axiom Audit}
\label{sec:audit}

The file \texttt{VizingColoring.lean} (2{,}784 lines, 126{,}470 bytes, namespace \texttt{VizingColoring}) compiles cleanly under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with zero imports, exit code~0, zero errors, zero warnings, and zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe}.

\begin{table}[h]
\centering
\begin{tabular}{@{}lc@{}}
\toprule
Standard Axiom Profile & Audited Declarations \\
\midrule
\texttt{[propext, Classical.choice, Quot.sound]} & 29 \\
\texttt{[propext, Quot.sound]} & 1 \\
Custom axioms / \texttt{sorry} / \texttt{native\_decide} & 0 \\
\midrule
Total audited declarations & 30 \\
\bottomrule
\end{tabular}
\caption{Summary of the \texttt{\#print axioms} audit recorded in \texttt{anc/verification.log}.}
\label{tab:axioms}
\end{table}

Table~\ref{tab:axioms} summarizes the full 30-declaration audit in \texttt{anc/verification.log}. The single declaration using only \texttt{[propext, Quot.sound]} is \texttt{deg\_le\_maxDeg}; the remaining 29 audited declarations (\texttt{length\_le\_of\_nodup\_subset}, \texttt{exists\_not\_mem\_of\_nodup\_length\_lt}, \texttt{mkEdge\_comm}, \texttt{mkEdge\_eq\_iff}, \texttt{exists\_maxDeg\_vertex}, \texttt{exists\_free\_color}, \texttt{findFreeColor\_isSome}, \texttt{chromatic\_index\_ge\_maxDeg}, \texttt{isTotal\_of\_numUncolored\_zero}, \texttt{setEdge\_valid\_some}, \texttt{numColored\_lt\_setEdge\_some}, \texttt{numColored\_move\_edge}, \texttt{ab\_deg\_le\_two}, \texttt{walkChainAux\_basic}, \texttt{walkChainAux\_nodup}, \texttt{kempeChain\_spec}, \texttt{swapOnChain\_spec}, \texttt{shiftFan\_spec}, \texttt{buildMaxFanAux\_spec}, \texttt{extendEdge\_spec}, \texttt{vizingColorAux\_spec}, \texttt{vizing\_theorem}, \texttt{exists\_vizing\_coloring}, \texttt{vizing\_dichotomy}, \texttt{edges\_le\_colors\_mul\_half}, \texttt{K3\_isClassTwo}, \texttt{C5\_isClassTwo}, \texttt{K4\_isClassOne}, and \texttt{K5\_isClassTwo}) depend only on \texttt{[propext, Classical.choice, Quot.sound]}.

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{VizingColoring.lean}) were generated with AI assistance (Google Gemini, Antigravity environment) and mechanically verified by the Lean~4.37.1 kernel (Lean FRO). No human authorship is claimed; the work is contributed by Jaden Wong. All mathematical claims in this paper are backed by the zero-warning, zero-import Lean~4.37.1 proof script and the \texttt{\#print axioms} verification log in \texttt{anc/verification.log}.


\begin{thebibliography}{9}

\bibitem{vizing1964}
V.~G. Vizing.
\newblock On an estimate of the chromatic class of a $p$-graph.
\newblock \emph{Diskret. Analiz}, 3:25--30, 1964.

\bibitem{misra1992}
J.~Misra and D.~Gries.
\newblock A constructive proof of {V}izing's theorem.
\newblock \emph{Information Processing Letters}, 41(3):131--133, 1992.

\bibitem{kempe1879}
A.~B. Kempe.
\newblock On the geographical problem of the four colours.
\newblock \emph{American Journal of Mathematics}, 2(3):193--200, 1879.

\bibitem{diestel2017}
R.~Diestel.
\newblock \emph{Graph Theory}, volume 173 of \emph{Graduate Texts in Mathematics}.
\newblock Springer, 5th edition, 2017.

\bibitem{moura2021}
L.~de~Moura and S.~Ullrich.
\newblock The {L}ean~4 theorem prover and programming language.
\newblock In \emph{Automated Deduction -- CADE 28}, LNCS 12699, pages 625--635. Springer, 2021.

\end{thebibliography}
\end{document}